\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Brascamp--Lieb constant one on a discrete group is decided by its abelian subgroups},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 2, December 22, 2026}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\Cfin}{C_{\mathrm{fin}}}
\newcommand{\hirsch}{h}

\newcommand{\rank}{\operatorname{rank}}

\title[Brascamp--Lieb constant one on discrete groups]{Brascamp--Lieb constant one on a discrete group\\ is decided by its abelian subgroups}
\author{Dakota Charles Baker}

\begin{document}

\begin{abstract}
Let $G$ be a discrete group, let $\phi_i\colon G\to G_i$ ($1\le i\le m$) be homomorphisms and let $c_i\ge 0$.
We study the best constant $C$ in the counting-measure inequality
$\sum_{g\in G}\prod_i f_i(\phi_i g)^{c_i}\le C\prod_i(\sum_y f_i(y))^{c_i}$.
We show that $C$ is finite if and only if three explicit conditions hold: a finiteness condition on intersections of kernels,
a rank condition on finitely generated free abelian subgroups, and finiteness of the supremum of
$|F|/\prod_i|\phi_i(F)|^{c_i}$ over finite subgroups $F$.  In that case $C$ equals this supremum.  Moreover $C=1$ if and only if $C=1$ on every finitely
generated abelian subgroup.  For exponents $c_i\le1$, these statements for abelian $G$, and the value formula for finite $G$, are known (Christ; Bennett--Jeong).
The proof uses an entropy formulation, a majorization lemma on the lattice of normal subgroups, a centralization step that, when the finiteness condition on intersections of kernels holds (otherwise $C=\infty$), reduces an arbitrary group to a finite-by-nilpotent one without changing the constant, and a rank argument in Hirsch length.
In the last section we compare the entropy vectors of finite groups with the covolume vectors of lattices: a group-characterizable vector on three labels, made of $S_3\times S_3$ and three factors $S_{65}$, lies at positive distance from the closure of the set of covolume vectors of lattices of covolume one all of whose saturated sublattices have covolume at least one.  The proof rests on a quantitative statement: if the sum of the pairwise defects of $m$ rational subspaces of a lattice all of whose saturated sublattices have covolume at least one is at most $1/16$, the redundancy of their covolumes exceeds the logarithm of an integer by at most $8/3$ times the sum of the pairwise defects.
\end{abstract}

\maketitle

\begin{center}
\small Version 2, December 22, 2026
\end{center}

\section{Introduction}

\subsection{The inequality}
Let $G$ be a discrete group, $\phi_i\colon G\to G_i$ homomorphisms to discrete groups, and $c_i\ge0$ real numbers ($1\le i\le m$).  With counting measure, the best constant $C=C(G;\phi,c)\in[1,\infty]$ is the least number such that
\begin{equation}\label{eq:BL}
\sum_{g\in G}\prod_{i=1}^m f_i(\phi_i(g))^{c_i}\ \le\ C\prod_{i=1}^m\Bigl(\sum_{y\in G_i}f_i(y)\Bigr)^{c_i}
\end{equation}
for all summable $f_i\colon G_i\to[0,\infty)$ that are not identically zero.  A map with $c_i=0$ contributes the factor $1$ to both sides and may be deleted; we use the convention $0^0=1$.  By monotone convergence, the same constant is obtained from finitely supported $f_i$.
For $G=\Z^d$ and $\phi_i$ projections to coordinate subspaces this is the discrete form of the Loomis--Whitney and Finner inequalities (Finner~\cite{Finner}, the product-space ancestor; see also \cite[\S7]{BCCT}).  For abelian $G$ and exponents $c_i\le1$ the optimal constant was determined by Christ~\cite[Thms.~1.1 and~1.2]{Christ}; see Bennett--Carbery--Christ--Tao~\cite[Thm.~2.4]{BCCT} for the finiteness criterion for finitely generated abelian groups and Christ--Demmel--Knight--Scanlon--Yelick~\cite[Thm.~1.3]{CDKSY} for finitely generated torsion-free abelian groups.  For a finite non-abelian group and $c_i\le1$ the constant is the maximum over subgroups of an explicit expression (Bennett--Jeong~\cite[Prop.~6.1 and the Remark after it, Prop.~6.2]{BennettJeong}), and Bennett and Jeong~\cite[\S6.2]{BennettJeong} describe analogues of the abelian theorems for non-commutative groups as quite plausible.

\subsection{Results}
Write $K_i=\ker\phi_i$ and, for $I\subseteq[m]=\{1,\dots,m\}$, $A_I=\bigcap_{i\in I}K_i$ (with $A_\varnothing=G$).  For a finitely generated abelian group $B$ put $\rank B=\dim_\Q(B\otimes\Q)$.

\begin{theorem}\label{thm:main}
Let $G$ be any discrete group, $\phi_i\colon G\to G_i$ homomorphisms ($1\le i\le m$) and $c_i\ge0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The constant $C$ in \eqref{eq:BL} is finite if and only if the following three conditions hold.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For every $I\subseteq[m]$ with $\sum_{i\notin I}c_i<1$ the subgroup $A_I$ is finite.
\item For every finitely generated free abelian subgroup $A\le G$,
\begin{equation}\label{eq:rank}
\rank A\le\sum_i c_i\rank\phi_i(A).
\end{equation}
\item The supremum
\begin{equation}\label{eq:Cfin}
\Cfin=\sup_{F\le G,\ |F|<\infty}\frac{|F|}{\prod_i|\phi_i(F)|^{c_i}}
\end{equation}
is finite.
\end{enumerate}
\item If $C<\infty$ then $C=\Cfin$.
\item $C=1$ if and only if $C(A;\phi|_A,c)=1$ for every finitely generated abelian subgroup $A\le G$ (restricted maps, same exponents).
\end{enumerate}
\end{theorem}

We record three special cases.

\begin{corollary}\label{cor:special}
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $G$ is finite, then $C=\max_{N\trianglelefteq G}|N|/\prod_i|\phi_i(N)|^{c_i}$, and the maximum over all subgroups is the same.  Equality in \eqref{eq:BL} is attained by $f_i=\mathbf 1_{\phi_i(N)}$ for a maximizing normal subgroup $N$.
\item If $G$ is torsion-free, then $C\in\{1,\infty\}$, and $C=1$ if and only if \eqref{eq:rank} holds for all finitely generated free abelian $A\le G$.
\item If $G$ is finitely generated and nilpotent, then $C<\infty$ if and only if \eqref{eq:rank} holds for all finitely generated free abelian $A\le G$, and then $C=\max_{F\le T}|F|/\prod_i|\phi_i(F)|^{c_i}$, where $T$ is the (finite) torsion subgroup of $G$.
\end{enumerate}
\end{corollary}

\begin{remark}
The constant need not be finite: for $G=\Z$, $\phi=\mathrm{id}$ and $c=\tfrac12$ one has $C=\infty$ (take $f=\mathbf 1_{[-L,L]}$).  Theorem~\ref{thm:main}(b) only asserts $C=\Cfin$ when $C<\infty$.  In (c) the word ``abelian'' cannot be replaced by ``cyclic''.  Let $G=\langle a\rangle\times Q_8$ with $a$ of order $2$ and let $z$ be the central involution of $Q_8$; put $K_1=\langle a\rangle$, $K_2=\langle z\rangle$, $K_3=\langle az\rangle$ (central, so normal), $\phi_i\colon G\to G/K_i$ and $c_i=\tfrac12$.  Write $g(F)=\log|F|-\sum_ic_i\log|\phi_i(F)|$ for a finite subgroup $F$ (Section~\ref{sec:entropy}).  For $V=\langle a,z\rangle\cong C_2^2$, $g(V)=\log4-\tfrac12\cdot3\log2=\tfrac12\log2>0$, so $C\ge e^{g(V)}=\sqrt2$, by the uniform law on $V$ (Lemma~\ref{lem:entropy}).  Every cyclic subgroup $F$ has $g(F')\le0$ for all its subgroups $F'$: the involutions of $G$ are $a,z,az$ (an involution $(a^e,q)$ needs $q^2=1$, so $q\in\{1,z\}$), and for each of them $g=\log2-\tfrac12(0+\log2+\log2)=0$; an element $x=(a^e,q)$ of order $4$ has $x^2=z$, so $F=\langle x\rangle$ meets $V$ in $\langle z\rangle$, giving $|\phi_1F|=|\phi_3F|=4$, $|\phi_2F|=2$ and $g(F)=2\log2-\tfrac52\log2<0$.  By Theorem~\ref{thm:finite}, applied to each cyclic subgroup, $C=1$ on every cyclic subgroup of $G$, although $C>1$.
\end{remark}

\subsection{Relation to earlier work}
For abelian $G$ and exponents $c_i\le1$, parts (a) and (b) of Theorem~\ref{thm:main} are, in an equivalent form, due to Christ~\cite[Thm.~1.2, \S6]{Christ} (see also the summary for finitely generated groups in Bennett--Jeong~\cite[Thm.~4.1]{BennettJeong}), and part (c) is then immediate; the case of finitely generated torsion-free abelian groups, with constant one, is due to Christ--Demmel--Knight--Scanlon--Yelick~\cite[Thm.~1.3]{CDKSY}.
For abelian $G$, condition~(1) follows from conditions~(2) and~(3): an infinite $A_I$ with $\sum_{i\notin I}c_i<1$ contains either an element of infinite order, against condition~(2), or arbitrarily large finite subgroups $F$, for which $|F|/\prod_i|\phi_iF|^{c_i}\ge|F|^{1-\sum_{i\notin I}c_i}$, against condition~(3).
For finite $G$ and $c_i\le1$ the formula of Corollary~\ref{cor:special}(i), with the maximum over all subgroups, is in Bennett--Jeong or follows at once from it: \cite[Prop.~6.1 and the Remark after it]{BennettJeong} treats a subgroup of a product $G_1\times\dots\times G_m$ of finite groups with the coordinate maps, and \cite[Prop.~6.2]{BennettJeong} arbitrary homomorphisms of finite groups, with an extremizer of the form $f_i=a_i\mathbf 1_{\Gamma_i}$, $\Gamma_i\le G_i$ (take $V=\bigcap_i\phi_i^{-1}\Gamma_i$).
  We are not aware of a statement or proof, for infinite non-abelian discrete groups, of the finiteness criterion, the identification $C=\Cfin$, or the reduction of constant one to finitely generated abelian subgroups.  Bennett and Jeong~\cite[\S6.2]{BennettJeong} say that analogues of their Theorems~4.1 and~4.2 for non-commutative groups remain quite plausible.  We make no priority claim, and we have not searched forward citations of these papers.  The proof below is not a limit of the finite case: a limit argument needs finite quotients in which a given finite set embeds, which fails for groups that are not residually finite, and even for residually finite groups finite subgroups of quotients do not lift to subgroups of $G$, so such a limit does not identify $C$ with $\Cfin$ or detect finiteness.  
For finitely generated abelian $G$, Christ~\cite[\S6]{Christ} splits $G$ into its finite torsion subgroup and the torsion-free quotient, where the constant is one under the rank condition (Christ--Demmel--Knight--Scanlon--Yelick~\cite[Thm.~3.6]{CDKSYarrays}; see also~\cite[Thm.~1.3]{CDKSY}).  He then reduces a general abelian group to a finitely generated one: under the rank condition $\bigcap_i\ker\phi_i$ has no element of infinite order, so when the supremum over finite subgroups is also finite, $\bigcap_i\ker\phi_i$ is finite; hence for finitely supported $f_i$ the set where $\prod_if_i(\phi_ix)\ne0$ is finite, and he passes to the subgroup it generates.  In a non-abelian group the elements of finite order need not form a subgroup, so the first step has no analogue in general.
  Instead we show (Section~\ref{sec:centralize}) that, under condition~(1) of Theorem~\ref{thm:main} (without which $C=\infty$), the constant does not change when $G$ is replaced by a subgroup that is nilpotent modulo a finite normal subgroup, and then treat finitely generated finite-by-nilpotent groups by a rank argument in Hirsch length (Section~\ref{sec:nilp}).  For compact Lie groups see Cowling--Li--Liang~\cite{CLL}.

\subsection{Entropy vectors and lattice prices}
Section~\ref{sec:lattice} concerns a different comparison.  A subgroup $G_i\le G$ of a finite group $G$ gives the entropy vector $S\mapsto\log[G:\bigcap_{i\in S}G_i]$ of a random coset (Chan--Yeung~\cite[Thm.~3.1]{ChanYeung}).  A family of rational subspaces $U_i$ of a Euclidean lattice $\Lambda$ gives the vector of covolumes $S\mapsto\log\operatorname{covol}(\Lambda\cap\sum_{i\in S}U_i)$.  We prove (Theorem~\ref{thm:W2F}) that, for a lattice all of whose saturated sublattices have covolume at least one, when the pairwise defects are small the redundancy of the covolume vector is almost the logarithm of an integer, and (Theorem~\ref{thm:strict}) that this fails for a group vector on three labels.  The key identity (Proposition~\ref{prop:angular}) is an exact form of the submodularity of heights of subspaces (Schmidt~\cite{Schmidt}, up to a constant; Struppeck--Vaaler~\cite[Thm.~1]{StruppeckVaaler}).

\subsection*{Conventions}
Logarithms are natural.  All random variables have finite support.  Subgroup commutators are $[x,y]=x^{-1}y^{-1}xy$ and left-normed: $[x,y_1,\dots,y_k]=[[x,y_1,\dots,y_{k-1}],y_k]$.

\subsection*{Version 2}
This version corrects the statement that the groups treated in Section~\ref{sec:nilp} are polycyclic (they are polycyclic-by-finite) and writes out the facts on Hirsch length used there, with no change to any theorem.  It writes out the proof of Lemma~\ref{lem:entropy} when the kernels of the maps meet in an infinite subgroup, the computations in the examples, two facts on principal angles and the description of the vectors $h_G$ by random cosets, and it extends Example~8.1 from $S_5$ to $S_n$.  It adds Lemma~\ref{lem:Am} on the set of covolume vectors, which corrects a remark of Version~1 on scaling: for $m\le2$ that set is closed under multiplication by positive real numbers, and for $m\ge3$ it is not.  Theorem~9.3 and Remark~9.4 of Version~1 are now Theorem~\ref{thm:strict} and Remark~9.5; the numbering of all other results and equations is unchanged.  It gives exact references for the results cited, credits Lemma~\ref{lem:entropy} to the entropy duality of Carlen and Cordero-Erausquin, limits the credit for abelian and finite groups to exponents $c_i\le1$, and corrects the description of Christ's reduction.  The abstract and the introduction now state the hypotheses of the centralization step and of Theorem~\ref{thm:W2F}.  No theorem, proposition or lemma of Version~1 has changed.

\section{The entropy formulation}\label{sec:entropy}

For a finitely supported random variable $X$ in $G$ put
\[
\cD(X)=\cD_{G}(X)=H(X)-\sum_ic_iH(\phi_iX).
\]
Lemma~\ref{lem:entropy} is the counting-measure case of the duality between Brascamp--Lieb inequalities and subadditivity of entropy due to Carlen and Cordero-Erausquin~\cite[Thm.~2.1]{CarlenCordero}; there the entropy inequality is required for all densities of finite entropy, and applying the theorem to finite subsets $S\subseteq G$, whose constants increase to $C$, shows that finitely supported $X$ suffice.  We include a direct proof.

\begin{lemma}\label{lem:entropy}
$\log C=\sup_X\cD(X)$, the supremum over finitely supported $X$.
\end{lemma}

\begin{proof}
Maps with $c_i=0$ have been deleted (Section~1), so $c_i>0$ for all $i$; if no map is left, read every sum over $i$ below as $0$.

\emph{Lower bound.}  Let $X$ have law $P$ and put $p_i=$ law of $\phi_iX$.  Take $f_i=p_i$ in \eqref{eq:BL}; these are finitely supported, and the right side is $C$.  For $g\in\operatorname{supp}P$ one has $p_i(\phi_ig)\ge P(g)>0$.  By Jensen's inequality for the concave function $\log$,
\[
\sum_{g}\prod_ip_i(\phi_ig)^{c_i}\ge\sum_{g\in\operatorname{supp}P}P(g)\frac{\prod_ip_i(\phi_ig)^{c_i}}{P(g)}\ \ge\ \exp\Bigl(\sum_gP(g)\log\frac{\prod_ip_i(\phi_ig)^{c_i}}{P(g)}\Bigr)=e^{\cD(X)},
\]
so $C\ge e^{\cD(X)}$.

\emph{Upper bound.}  Put $D^*=\sup_X\cD(X)\in[0,\infty]$; we may assume $D^*<\infty$.  By Section~1 it suffices to treat finitely supported $f_i$, not identically zero.  Let $S=\{g\in G:f_i(\phi_ig)>0\ \forall i\}$; a term of the left side of \eqref{eq:BL} with $g\notin S$ vanishes, because $c_i>0$.  The set $S$ need not be finite (it is a finite union of cosets of $A_{[m]}$), so we argue on finite subsets.  The left side of \eqref{eq:BL} is a sum of nonnegative terms, hence equals the supremum of $\sum_{g\in S'}e^{F(g)}$ over finite $S'\subseteq S$, where $F(g)=\sum_ic_i\log f_i(\phi_ig)$.  Fix a nonempty finite $S'\subseteq S$, put $Z=\sum_{g\in S'}e^{F(g)}$, and let $X$ have the law $Q(g)=e^{F(g)}/Z$ on $S'$.  Then $-\log Q(g)=\log Z-F(g)$ on $S'$, so
\[
\log Z=H(X)+\E\,F(X)=H(X)+\sum_ic_i\,\E\log f_i(\phi_iX).
\]
Let $p_i$ be the law of $\phi_iX$; then $f_i>0$ on $\operatorname{supp}p_i$, and Jensen's inequality gives
$\E\log f_i(\phi_iX)+H(p_i)=\sum_yp_i(y)\log\frac{f_i(y)}{p_i(y)}\le\log\sum_{y\in\operatorname{supp}p_i}f_i(y)\le\log\sum_yf_i(y)$, that is, $\E\log f_i(\phi_iX)\le\log\sum_yf_i(y)-H(p_i)$.
Multiplying by $c_i\ge0$ and adding,
\[
\log Z\le\cD(X)+\sum_ic_i\log\Bigl(\sum_yf_i(y)\Bigr)\le D^*+\sum_ic_i\log\Bigl(\sum_yf_i(y)\Bigr).
\]
Taking the supremum over finite $S'\subseteq S$ (the case $S'=\varnothing$ contributes $0$) gives \eqref{eq:BL} with the constant $e^{D^*}$, so $C\le e^{D^*}$.
\end{proof}

Let $N\trianglelefteq G$.  The maps $\phi_i$ induce homomorphisms $\bar\phi_i\colon G/N\to\phi_i(G)/\phi_i(N)$ (the image $\phi_i(N)$ is normal in $\phi_i(G)$), and we write $C_{G/N}$ for the constant of $G/N$ with these maps and $C_N$ for the constant of $N$ with the restrictions $\phi_i|_N$.

\begin{lemma}\label{lem:quot}
For $N\trianglelefteq G$ and $X$ finitely supported in $G$ let $\bar X=XN\in G/N$.  Then
\[
\cD_G(X)\le\cD_{G/N}(\bar X)+\E_{\bar X}\,\cD_N(X'_{\bar X}),
\]
where $X'_{gN}$ is the law of $g^{-1}X$ conditioned on $\bar X=gN$ (a random variable in $N$).  In particular $C_G\le C_{G/N}\,C_N$.  Also $C_N\le C_G$.
\end{lemma}

\begin{proof}
$H(X)=H(\bar X)+H(X\mid\bar X)$, and $H(X\mid\bar X=gN)=H(X'_{gN})$ because translation preserves entropy.  Next, $\bar Y_i=\phi_i(X)\phi_i(N)=\bar\phi_i(\bar X)$ is a function of $\bar X$.  So $H(\phi_iX)=H(\bar Y_i)+H(\phi_iX\mid\bar Y_i)\ge H(\bar Y_i)+H(\phi_iX\mid\bar X)$ and $H(\phi_iX\mid\bar X=gN)=H(\phi_i(g^{-1}X)\mid\bar X=gN)=H(\phi_iX'_{gN})$ since left translation by $\phi_i(g)^{-1}$ preserves entropy.  Multiply by $-c_i\le0$ and add.  The last assertion is Lemma~\ref{lem:entropy}, and $C_N\le C_G$ because finitely supported random variables on $N$ are such on $G$ with the same entropies.
\end{proof}

\section{A majorization lemma on the lattice of normal subgroups}\label{sec:major}

\begin{lemma}\label{lem:major}
Let $L$ be a lattice with least element $\bot$ and greatest element $\top$, and let $r\colon L\to[0,\infty)$ be increasing and modular, $r(a\vee b)+r(a\wedge b)=r(a)+r(b)$, with $r(a)>0$ for $a\ne\bot$.  Let $f\colon L\to[0,\infty)$ be increasing, supermodular, $f(a\vee b)+f(a\wedge b)\ge f(a)+f(b)$, with $f(\bot)=0$.  Assume $f$ and $r$ take finitely many values.  Then there are a chain $\bot=N_0<N_1<\dots<N_s=\top$ and numbers $a_1\ge a_2\ge\dots\ge a_s\ge0$ such that for every $Y\in L$
\begin{equation}\label{eq:major}
f(Y)\le\sum_{\ell=1}^sa_\ell\bigl(r(Y\wedge N_\ell)-r(Y\wedge N_{\ell-1})\bigr),
\end{equation}
with equality for $Y=\top$.
\end{lemma}

\begin{proof}
Put $N_0=\bot$.  Given $N_{\ell-1}$ with $r(N_{\ell-1})<r(\top)$, let $a_\ell$ be the maximum of
$\bigl(f(B)-f(N_{\ell-1})\bigr)/\bigl(r(B)-r(N_{\ell-1})\bigr)$ over $B\ge N_{\ell-1}$ with $r(B)>r(N_{\ell-1})$; the set of values is finite, so a maximizer $N_\ell$ exists, and $r$ strictly increases along the construction, so it stops, say at $N_{s'}$ with $r(N_{s'})=r(\top)$ (every $B\ge N_{s'}$ has $r(B)=r(N_{s'})$, in particular $B=\top$).  Put $N_s:=\top$ in place of $N_{s'}$ (with $s=s'$).

(i) \emph{Slopes decrease.}  If $B\ge N_\ell$, $r(B)>r(N_\ell)$ had ratio $>a_\ell$ over $N_\ell$, then its ratio over $N_{\ell-1}$ is a weighted average of $a_\ell$ and that ratio, hence exceeds $a_\ell$, contradicting maximality.  Hence $a_{\ell+1}\le a_\ell$, and $a_s\ge0$ because $f$ is increasing.

(ii) \emph{Zero rank increments carry no gain.}  If $B\ge N_{\ell-1}$ and $r(B)=r(N_{\ell-1})$, then $f(B)=f(N_{\ell-1})$.  For $\ell\ge2$: otherwise $B$ would have a strictly larger ratio than $N_{\ell-1}$ over $N_{\ell-2}$.  For $\ell=1$: $B=\bot$ since $r(B)=0$.  In particular $f(\top)=f(N_{s'})$, so equality holds at $Y=\top$: each $N_\ell$ attains its ratio, and the sum telescopes to $f(\top)$.

(iii) \emph{The inequality.}  Put $a=Y\wedge N_\ell$, $b=N_{\ell-1}$; then $a\wedge b=Y\wedge N_{\ell-1}$.  Supermodularity gives $f(a)-f(a\wedge b)\le f(a\vee b)-f(b)$.  Since $a\vee b\ge N_{\ell-1}$, the right side is at most $a_\ell\,(r(a\vee b)-r(N_{\ell-1}))$ if $r(a\vee b)>r(N_{\ell-1})$, by maximality, and is $0$ otherwise, by (ii).  By modularity $r(a\vee b)-r(b)=r(a)-r(a\wedge b)$.  Summing over $\ell$ and using $f(Y\wedge N_0)=0$, $Y\wedge N_s=Y$ gives \eqref{eq:major}.
\end{proof}

For a finitely supported random variable $X$ in $G$, define on the lattice of normal subgroups
\begin{equation}\label{eq:fX}
f_X(N)=H(X\mid XN)=H(X)-H(XN),
\end{equation}
where $XN\in G/N$ is the coset.

\begin{lemma}\label{lem:fX}
$f_X$ is increasing and supermodular, $f_X(1)=0$, and it takes finitely many values.  For $A\le B$ normal, $f_X(B)-f_X(A)\le\log[B:A]$ when $[B:A]<\infty$.
\end{lemma}

\begin{proof}
If $N\le M$, then $XM$ is a function of $XN$, so $H(XM)\le H(XN)$ and $f_X(N)\le f_X(M)$.  Let $U=XN$, $V=XM$, $W=X(N\cap M)$, $Z=X(NM)$.  Then $W\leftrightarrow(U,V)$ bijectively (if $xN=x'N$ and $xM=x'M$ then $x^{-1}x'\in N\cap M$) and $Z$ is a function of $U$.  The inequality $f_X(N)+f_X(M)\le f_X(N\cap M)+f_X(NM)$ reads $H(U,V)+H(Z)\le H(U)+H(V)$, i.e.\ $H(V\mid U)\le H(V\mid Z)$, which holds because $Z$ is a function of $U$ (conditioning on the finer variable lowers entropy), and $Z$ is also a function of $V$, since $M\le NM$, so $H(V\mid Z)=H(V)-H(Z)$.  The values depend only on the partition of the finite support into cosets.  Finally $f_X(B)-f_X(A)=H(XA\mid XB)\le\log[B:A]$, because given $XB$ the coset $XA$ ranges over at most $[B:A]$ values.
\end{proof}

\section{Finite groups}\label{sec:finite}

For a subgroup $F\le G$ put
\[
g(F)=\log|F|-\sum_ic_i\log|\phi_i(F)|.
\]

\begin{theorem}\label{thm:finite}
If $G$ is finite, $\log C=\max_{N\trianglelefteq G}g(N)=\max_{F\le G}g(F)$.
\end{theorem}

\begin{proof}
For a subgroup $F$, the uniform law on $F$ has $\cD=g(F)$, so $\log C\ge\max_Fg(F)\ge\max_{N\trianglelefteq G}g(N)$ by Lemma~\ref{lem:entropy}.  Conversely let $X$ be given.  Apply Lemma~\ref{lem:major} with $L$ the lattice of normal subgroups, $r(N)=\log|N|$ (modular because $|NM||N\cap M|=|N||M|$; positive on $N\ne1$), $f=f_X$ (Lemma~\ref{lem:fX}).  Since $XG$ is a point, $f_X(G)=H(X)$.  Since $\phi_iX$ and $XK_i$ determine each other, $H(\phi_iX)=H(X)-f_X(K_i)$.  Inequality \eqref{eq:major} at $Y=K_i$, with equality at $Y=G$, gives
\[
\begin{split}
H(\phi_iX)=f_X(G)-f_X(K_i)&\ge\sum_\ell a_\ell\bigl[(r(N_\ell)-r(N_{\ell-1}))-(r(N_\ell\cap K_i)-r(N_{\ell-1}\cap K_i))\bigr]\\
&=\sum_\ell a_\ell\log\frac{|\phi_iN_\ell|}{|\phi_iN_{\ell-1}|},
\end{split}
\]
as $|N|/|N\cap K_i|=|\phi_i N|$.  With $H(X)=\sum_\ell a_\ell\log(|N_\ell|/|N_{\ell-1}|)$ and $c_i\ge0$,
\[
\cD(X)\le\sum_{\ell=1}^sa_\ell\bigl(g(N_\ell)-g(N_{\ell-1})\bigr)=\sum_{\ell=1}^s(a_\ell-a_{\ell+1})\,g(N_\ell),\qquad a_{s+1}:=0,
\]
using $g(N_0)=g(1)=0$.  The coefficients are nonnegative with sum $a_1$, and $a_1\le1$ because $a_1=\max_B f_X(B)/\log|B|\le1$ by Lemma~\ref{lem:fX}.  Since $g(1)=0$, the right side is at most $\max_Ng(N)$.
\end{proof}

This proves Corollary~\ref{cor:special}(i).  For the extremal functions let $N$ be a maximizing normal subgroup and $f_i=\mathbf 1_{\phi_iN}$: the left side of \eqref{eq:BL} is at least $|N|$, since every $g\in N$ contributes $1$, and the right side is $C\prod_i|\phi_iN|^{c_i}=|N|$; so equality holds.

\section{Finitely generated finite-by-nilpotent groups}\label{sec:nilp}

We use the following standard facts; numbering is that of Dru\c{t}u--Kapovich~\cite{DrutuKapovich}, and see also Segal~\cite{Segal} and Robinson~\cite{Robinson}.  A finitely generated nilpotent group is polycyclic \cite[Prop.~13.75]{DrutuKapovich}; its elements of finite order form a finite characteristic subgroup, with torsion-free quotient \cite[Thm.~13.64, Cor.~13.66, Cor.~13.70]{DrutuKapovich}.  Subgroups, quotients and extensions of polycyclic groups are polycyclic \cite[Prop.~13.73]{DrutuKapovich}; in particular polycyclic groups are finitely generated and satisfy the maximal condition on subgroups.  The number $\hirsch$ of infinite factors in a series with cyclic factors of a polycyclic group does not depend on the series \cite[Prop.~13.85]{DrutuKapovich}.  For $N\trianglelefteq Q$ polycyclic, a series of $N$ followed by the preimage of a series of $Q/N$ is a series of $Q$, so $\hirsch(Q)=\hirsch(N)+\hirsch(Q/N)$; intersecting a series of $Q$ with a subgroup $B$ gives a series of $B$ whose factors embed in those of $Q$, so $\hirsch(B)\le\hirsch(Q)$.  A polycyclic group has $\hirsch=0$ if and only if it is finite.

Call a group $Q$ \emph{polycyclic-by-finite} if it has a polycyclic subgroup $Q_0$ of finite index, and put $\hirsch(Q)=\hirsch(Q_0)$.  This does not depend on $Q_0$.  If $R\le Q_0$ has finite index, then $R$ contains a subgroup $N\trianglelefteq Q_0$ of finite index, and additivity gives $\hirsch(Q_0)=\hirsch(N)=\hirsch(R)$; apply this to $R=Q_0\cap Q_1$ inside two choices $Q_0,Q_1$.  Subgroups and quotients of polycyclic-by-finite groups are polycyclic-by-finite: for $B\le Q$ and $N\trianglelefteq Q$ use $B\cap Q_0$ and $Q_0N/N\cong Q_0/(Q_0\cap N)$.  For $N\trianglelefteq Q$ additivity holds,
\[
\hirsch(Q)=\hirsch(Q_0)=\hirsch(Q_0\cap N)+\hirsch(Q_0/(Q_0\cap N))=\hirsch(N)+\hirsch(Q/N),
\]
and so does monotonicity, $\hirsch(B)=\hirsch(B\cap Q_0)\le\hirsch(Q_0)=\hirsch(Q)$.  Hence $\hirsch(MN)+\hirsch(M\cap N)=\hirsch(M)+\hirsch(N)$ for $M,N\trianglelefteq Q$, since $MN/N\cong M/(M\cap N)$.  A polycyclic-by-finite group satisfies the maximal condition on subgroups, since $B\cap Q_0$ is finitely generated and of finite index in $B$.  It has $\hirsch=0$ exactly when it is finite, so a nontrivial torsion-free one has $\hirsch\ge1$.  For a finitely generated abelian group, $\hirsch=\rank$ \cite[Cor.~13.17]{DrutuKapovich}.

Call a group $P$ \emph{good} if it is finitely generated and has a finite normal subgroup $T$ containing all elements of finite order with $P/T$ torsion-free nilpotent.  Such $P$ is polycyclic-by-finite, though not polycyclic in general ($P=T=A_5$ is good).  Indeed, the centralizer $\Xi_P=\{x\in P:xt=tx\ \forall t\in T\}$ has finite index, since $P/\Xi_P$ embeds in $\operatorname{Aut}T$.  Its subgroup $\Xi_P\cap T$ is finite abelian, and $\Xi_P/(\Xi_P\cap T)\cong\Xi_PT/T$ is a subgroup of the polycyclic group $P/T$; so $\Xi_P$ is polycyclic.  Every subgroup $B\le P$ is again good with $T_B=B\cap T$: $B$ is finitely generated by the maximal condition, $B\cap T$ contains every element of finite order of $B$, and $B/(B\cap T)\cong BT/T\le P/T$.  For maps $\phi_i$ on $P$ and a subgroup $B$ put $\delta(B)=\hirsch(B)-\sum_ic_i\hirsch(\phi_iB)$; this is defined because $\phi_iB\cong B/(B\cap K_i)$ is polycyclic-by-finite.

\begin{proposition}\label{prop:nilp}
Let $P$ be good and suppose $\delta(B)\le0$ for all $B\le P$.  Then $C_P=\max_{F\le T}|F|/\prod_i|\phi_iF|^{c_i}$.
\end{proposition}

\begin{proof}
Every finite subgroup lies in $T$, so $C_P\ge C_T=e^{\max g(F)}$ (Theorem~\ref{thm:finite}).  Let $\bar P=P/T$ and use the maps $\bar\phi_i\colon\bar P\to\phi_iP/\phi_iT$.  For a normal subgroup $\bar N=N/T$ we have $\hirsch(\bar N)=\hirsch(N)$ and $\hirsch(\bar\phi_i\bar N)=\hirsch(\phi_iN)$ since $T,\phi_iT$ are finite.  Apply Lemma~\ref{lem:major} to the lattice of normal subgroups of $\bar P$ with $r=\hirsch$ (increasing, modular, positive on nontrivial subgroups since $\bar P$ is torsion-free) and $f=f_X$.  As in the proof of Theorem~\ref{thm:finite}, replacing $\log|\cdot|$ by $\hirsch$ (the two identities used there become $H(\bar\phi_iX)=H(X)-f_X(\bar K_i)$, where $\bar K_i=\ker\bar\phi_i$, and $\hirsch(\bar N)-\hirsch(\bar N\cap\bar K_i)=\hirsch(\bar\phi_i\bar N)$, by additivity),
$\cD_{\bar P}(X)\le\sum_\ell(a_\ell-a_{\ell+1})\delta(N_\ell)\le0$ (here no bound on $a_1$ is needed, and $\delta(N_\ell)=\hirsch(N_\ell)-\sum c_i\hirsch(\phi_iN_\ell)$ is $\le0$ by hypothesis).  So $C_{\bar P}=1$.  Lemma~\ref{lem:quot} with $N=T$ gives $C_P\le C_T$.
\end{proof}

\begin{lemma}\label{lem:witness}
Let $P$ be good.  If $\delta(B)>0$ for some subgroup $B\le P$, then $\delta(A)>0$ for some finitely generated free abelian subgroup $A\le P$.
\end{lemma}

\begin{proof}
Choose $B_0\le P$ with $\delta(B_0)>0$ and $\hirsch(B_0)$ minimal; then $\hirsch(B_0)>0$.  Let $T_0=B_0\cap T$ and $B=B_0/T_0$, which is finitely generated, torsion-free nilpotent, with the induced maps $\bar\phi_i\colon B\to\phi_iB_0/\phi_iT_0$ (kernels $\bar K_i$).  Hirsch lengths of $B$ and of the images are unchanged, so $\delta(B)=\delta(B_0)>0$, and, by minimality, $\delta(S)\le0$ for every subgroup $S\le B$ with $\hirsch(S)<\hirsch(B)$ (apply minimality to the preimage of $S$ in $B_0$).

\emph{Claim: if $u\colon B\to B$ is an endomorphism preserving each $\bar K_i$, then $\delta(B)\le\delta(\ker u)+\delta(uB)$.}  Indeed $\bar\phi_i(b)\mapsto\bar\phi_i(ub)$ is a well-defined endomorphism $u_i$ of $\bar\phi_i(B)$, with image $\bar\phi_i(uB)$ and kernel containing $\bar\phi_i(\ker u)$, so $\hirsch(\bar\phi_iB)\ge\hirsch(\bar\phi_i\ker u)+\hirsch(\bar\phi_iuB)$.  Since $\hirsch(B)=\hirsch(\ker u)+\hirsch(uB)$ and $c_i\ge0$, the claim follows.

Suppose $B$ is nonabelian.  Pick $x\in Z_2(B)\setminus Z(B)$ (it exists: $B/Z(B)$ is a nontrivial nilpotent group, so has nontrivial centre) and let $u(y)=[x,y]$.  Since $[x,yy']=[x,y'][x,y]^{y'}$ and $[x,y]$ is central, $u$ is a homomorphism into $Z(B)$; it maps every normal subgroup into itself, in particular each $\bar K_i$.  Now $u(B)\ne1$ and $B$ is torsion-free, so $\hirsch(uB)\ge1$; $x\in\ker u$ has infinite order, so $\hirsch(\ker u)\ge1$.  Hence both have Hirsch length less than $\hirsch(B)$, so $\delta(\ker u),\delta(uB)\le0$, contradicting the claim.  So $B$ is abelian, i.e.\ $B_0$ is finite-by-abelian.

Let $\Xi=\Xi_{B_0}=\{x\in B_0:xt=tx\ \forall t\in T_0\}$, the centralizer of $T_0=T_{B_0}$, of finite index in $B_0$ (since $B_0/\Xi$ embeds in $\operatorname{Aut}T_0$).  Then $\Xi\cap T_0$ is central in $\Xi$, and $[\Xi,\Xi]\subseteq \Xi\cap T_0$ because $\Xi/(\Xi\cap T_0)$ embeds in the abelian group $B_0/T_0$.  So $\Xi$ has class at most $2$ and finite central derived group; let $e$ be its exponent.  In class $2$, $[c^e,d]=[c,d]^e=1$, so $\Xi^e$ (generated by $e$th powers) is generated by central elements, hence abelian, and finitely generated; $\Xi/\Xi^e$ is a finitely generated nilpotent group of finite exponent, hence finite \cite[Prop.~13.65]{DrutuKapovich}.  Thus $\Xi^e$ is a finitely generated abelian group of finite index in $B_0$, containing a free abelian subgroup $A$ of finite index \cite[Cor.~13.17]{DrutuKapovich}.  Finite index changes no Hirsch length, so $\delta(A)=\delta(B_0)>0$.
\end{proof}

\section{Centralization of kernel intersections}\label{sec:centralize}

Assume condition (1) of Theorem~\ref{thm:main}.  Call $I$ \emph{insufficient} if $\sum_{i\notin I}c_i<1$; $[m]$ is insufficient.  Let $\Phi=\prod_{I\ \text{insufficient}}A_I$, a finite normal subgroup of $G$.  For $H\le G$ write $Z^\Phi_j(H)$ for the preimage in $H$ of $Z_j(H/(H\cap \Phi))$, the $j$th term of the upper central series; $Z^\Phi_0(H)=H\cap \Phi$.  Heredity: for $D\le H$, $D\cap Z^\Phi_j(H)\subseteq Z^\Phi_j(D)$, because $D/(D\cap \Phi)\cong D(H\cap \Phi)/(H\cap \Phi)\le H/(H\cap \Phi)$ and $x\in Z_j(Q)\iff[x,q_1,\dots,q_j]=1$ for all $q_k\in Q$.

\begin{proposition}\label{prop:central}
Assume condition \textup{(1)}.  There is a subgroup $H\le G$ with $C_H=C_G$ such that $H/(H\cap \Phi)$ is nilpotent of class at most $m$.
\end{proposition}

\begin{proof}
Process the subsets $I\subseteq[m]$ in order of decreasing size, maintaining a subgroup $H$ with $C_H=C_G$ and the property
\begin{equation}\label{eq:inv}
H\cap A_{I'}\subseteq Z^\Phi_{m-|I'|}(H)\quad\text{for every processed }I'.
\end{equation}
By heredity \eqref{eq:inv} survives passing to a subgroup of $H$.  Start with $H=G$.  For insufficient $I$ we have $A_I\le \Phi$, so $H\cap A_I\subseteq Z_0^\Phi(H)$ and \eqref{eq:inv} holds for $I$ at once; in particular for $I=[m]$.

Let $I$ be sufficient, $j=m-|I|\ge1$, and suppose \eqref{eq:inv} holds for all larger subsets.  For $i\notin I$, as $K_i$ and $A_I$ are normal in $G$,
\[
[H\cap K_i,\,H\cap A_I]\subseteq H\cap A_{I\cup\{i\}}\subseteq Z^\Phi_{j-1}(H).
\]
Put $Z=Z^\Phi_{j-1}(H)\trianglelefteq H$ and $D=\{g\in H:[g,a]\in Z\ \forall a\in H\cap A_I\}$.  It is the preimage of the centralizer in $H/Z$ of the image of the normal subgroup $H\cap A_I$, hence $D\trianglelefteq H$, and $D\supseteq H\cap K_i$ for all $i\notin I$.  On $H/D$ the induced maps $\psi_i\colon H/D\to\phi_iH/\phi_iD$ with $i\notin I$ are injective, since the kernel of $H\to\phi_iH/\phi_iD$ is $(H\cap K_i)D=D$.  For $Y$ a finitely supported random variable on $H/D$, $H(\psi_iY)=H(Y)$ for $i\notin I$, so
$\cD_{H/D}(Y)\le(1-\sum_{i\notin I}c_i)H(Y)\le0$, i.e.\ $C_{H/D}=1$.  By Lemma~\ref{lem:quot}, $C_H\le C_D\le C_H$.  Replace $H$ by $D$.  For $a\in D\cap A_I$ and $d\in D$, $[d,a]\in D\cap Z\subseteq Z^\Phi_{j-1}(D)$ (heredity), so $a\in Z^\Phi_j(D)$, which is \eqref{eq:inv} for $I$.

After $I=\varnothing$ has been processed, $H\subseteq Z^\Phi_m(H)$, i.e.\ $H/(H\cap \Phi)$ is nilpotent of class at most $m$.
\end{proof}

No finite generation, amenability, residual finiteness or topology enters.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\emph{Necessity and $C\ge\Cfin$.}  The uniform law on a finite $F\le G$ gives $C\ge|F|/\prod|\phi_iF|^{c_i}$, hence $C\ge\Cfin$ and condition~(3) is necessary.  Condition~(1): if $A_I$ is infinite and $\sum_{i\notin I}c_i<1$, take $X$ uniform on $n$ points of $A_I$; $\phi_iX$ is constant for $i\in I$ and $H(\phi_iX)\le\log n$ otherwise, so $\cD(X)\ge(1-\sum_{i\notin I}c_i)\log n\to\infty$.  Condition~(2): let $A\cong\Z^d$ with $d>\sum_ic_ir_i$, $r_i=\rank\phi_i(A)$, and $X$ uniform on $\{0,\dots,L-1\}^d\subset A$.  As $\phi_i(A)\cong\Z^{r_i}\oplus(\text{finite})$, the image of the box has $O(L^{r_i})$ elements; so $\cD(X)\ge(d-\sum c_ir_i)\log L-O(1)\to\infty$.

\emph{Sufficiency.}  Assume conditions (1)--(3).  Let $\Phi$ and $H$ be as in Proposition~\ref{prop:central}, so $C_G=C_H$.  Let $X$ be finitely supported in $H$ and $P=\langle\operatorname{supp}X\rangle$.  Then $P/(P\cap \Phi)$ embeds in the nilpotent group $H/(H\cap \Phi)$; as $P$ is finitely generated, the torsion subgroup of $P/(P\cap \Phi)$ is finite and its preimage $T_P$ is finite, normal, contains all torsion elements of $P$ (they map to torsion), and $P/T_P$ is torsion-free nilpotent.  So $P$ is good.  By condition~(2) and Lemma~\ref{lem:witness}, $\delta\le0$ on all subgroups of $P$, hence by Proposition~\ref{prop:nilp}, $\cD(X)\le\log C_P=\max_{F\le T_P}g(F)\le\log\Cfin$.  Thus $C_G=C_H\le\Cfin\le C_G$, proving (a) and (b).

\emph{Proof of (c).}  ($\Rightarrow$) For $A\le G$, $C_A\le C_G$ and $C_A\ge1$ (point masses).  ($\Leftarrow$) Assume $C_A=1$ for every finitely generated abelian $A\le G$.  Let $g\ne1$.  If $g$ has finite order $n$, the uniform law on $\langle g\rangle$ has $\cD\le0$, i.e.\ $\log n\le\sum_ic_i\log|\phi_i\langle g\rangle|\le(\sum_{\phi_i(g)\ne1}c_i)\log n$.  If $g$ has infinite order, the uniform law on $\{g^k:0\le k<L\}$ has $\cD\ge(1-\sum_{\phi_i(g)\ne1}c_i)\log L$, which must stay bounded.  In both cases $\sum_{\phi_i(g)\ne1}c_i\ge1$.  Hence if $\sum_{i\notin I}c_i<1$ then $A_I=1$ (an element $g\ne1$ of $A_I$ would have $\{i:\phi_ig\ne1\}\subseteq I^c$).  So condition~(1) holds with $\Phi=1$, and Proposition~\ref{prop:central} gives a nilpotent subgroup $H$ with $C_H=C_G$.  Let $X$ be finitely supported in $H$, $P=\langle\operatorname{supp}X\rangle$ (finitely generated nilpotent, hence good, with $T_P$ its torsion subgroup).  Condition (2) holds on free abelian subgroups because $C_A=1$ forces $\delta(A)\le0$ by the necessity argument; Lemma~\ref{lem:witness} gives $\delta\le0$ on all subgroups, and Proposition~\ref{prop:nilp} gives $C_P=\max_{F\le T_P}e^{g(F)}$.  It remains to see $g(F)\le0$ for every finite $F\le T_P$.  Suppose not and choose $F$ of least order with $g(F)>0$.  $F$ is not abelian (since $C_F=1$ gives $g(F)\le0$ for abelian $F$).  $F$ is nilpotent; pick $x\in Z_2(F)\setminus Z(F)$ and $u=[x,\cdot]$.  Exactly as in Lemma~\ref{lem:witness} (with $\log|\cdot|$ for $\hirsch$) $g(F)\le g(\ker u)+g(uF)$, and $\ker u,uF$ are proper subgroups of $F$ ($u\neq1$, $uF\subseteq Z(F)\neq F$), so one has $g>0$, contradicting minimality.  So $\cD(X)\le0$ for all $X$, and $C_G=1$. \qed

\emph{Proof of Corollary~\ref{cor:special}.}  (i) is Theorem~\ref{thm:finite}.  For (ii) and (iii) note that condition~(1) follows from condition~(2) when $G$ is torsion-free or finitely generated nilpotent: if $A_I$ is infinite it contains an element $a$ of infinite order, and $\rank\phi_i\langle a\rangle=0$ for $i\in I$, so $\sum_ic_i\rank\phi_i\langle a\rangle\le\sum_{i\notin I}c_i<1=\rank\langle a\rangle$.  In (iii) condition (3) is automatic since finite subgroups lie in the finite torsion subgroup; in (ii) $\Cfin=1$.  \qed

\section{Examples}

\begin{example}
Let $G=S_3$ with $\phi_1=\mathrm{id}$, $\phi_2=\operatorname{sgn}$, $c_1=c_2=\tfrac12$.  Then $g(A_3)=\log(3/\sqrt3)$, $g(S_3)=\log(6/\sqrt{6\cdot2})$, so $C=\sqrt3$, attained at $A_3$ and $S_3$.  
More generally, for $G=S_n$ ($n\ge2$) with $\phi_1=\mathrm{id}$, $\phi_2=\operatorname{sgn}$ and $c_1=c_2=\tfrac12$, every subgroup $F$ has $|\phi_1F|=|F|$ and $|\phi_2F|=[F:F\cap A_n]$, so
\[
g(F)=\log|F|-\tfrac12\log|F|-\tfrac12\log[F:F\cap A_n]=\tfrac12\log|F\cap A_n|\le\tfrac12\log\frac{n!}2,
\]
with equality exactly for $F=A_n$ and $F=S_n$.  By Theorem~\ref{thm:finite}, $C=\sqrt{n!/2}$; for $S_5$ this is $C=\sqrt{60}$ (indeed $g(A_5)=\log(60/\sqrt{60})$ and $g(S_5)=\log(120/\sqrt{120\cdot2})$).
\end{example}

\begin{example}
Let $G=Q_8$ with the three maps to $C_2$ having distinct kernels of index two and $c_i=\tfrac23$.  Then $g(Z)=\log2$, $g(Q_8)=\log(8/4)=\log 2$, and subgroups of order $4$ give $2^{2/3}$, so $C=2$.  
The group $Q_8/Z$ has order $4$ and every $x\in Q_8$ has $x^2\in Z$, so $Q_8/Z\cong\mathbb F_2^2$.  The three kernels are distinct subgroups of order $4$ containing $Z$ (the only subgroup of order $2$), so the induced maps $\bar\phi_i\colon Q_8/Z\to\phi_i(Q_8)/\phi_i(Z)=C_2$ have the three distinct lines $K_i/Z$ as kernels: they are the three nonzero linear forms on $\mathbb F_2^2$.  Each line is the kernel of exactly one form, so a line $\ell$ has $g(\ell)=\log2-\tfrac23(0+\log2+\log2)=-\tfrac13\log2$, and $g(\mathbb F_2^2)=\log4-\tfrac23\cdot3\log2=0=g(0)$.  By Theorem~\ref{thm:finite} the constant on $Q_8/Z$ is $e^0=1$, which is also its supremum over (finite) subgroups.
\end{example}

\begin{example}
For $G$ the Heisenberg group of order $p^3$, pull back the $p+1$ nonzero linear forms (up to scalar) of the abelianization to maps $G\to C_p$, with $c_i=2/(p+1)$.  Then $g(Z)=\log p$ and $g(G)=\log(p^3/p^2)=\log p$, so $C\ge p$.
The normal subgroups of $G$ are $1$, $Z$, the $p+1$ subgroups of order $p^2$ and $G$: a subgroup of order $p^2$ has index $p$, so it is normal and contains $[G,G]=Z$, and these subgroups correspond to the $p+1$ lines of $G/Z\cong\mathbb F_p^2$; a normal subgroup of order $p$ meets the centre nontrivially, so it is $Z$.  Theorem~\ref{thm:finite} (the extremum is over normal subgroups, and the subgroups of order $p^2$ give $p^{2/(p+1)}$) gives $C=p$.
\end{example}

\begin{example}
Let $G=\Z\rtimes\Z/2=D_\infty=\langle r,s\mid s^2=1,\ srs=r^{-1}\rangle$.  Its elements are the translations $r^k$ and the reflections $sr^j$ ($k,j\in\Z$); every reflection has order $2$, since $(sr^j)^2=(sr^js^{-1})r^j=r^{-j}r^j=1$, and $r^{-k}s=sr^k$.

\emph{Every nontrivial normal subgroup $N$ is infinite.}  If $N$ contains a translation $r^k\ne1$, it contains the infinite group $\langle r^k\rangle$.  Otherwise it contains a reflection $sr^j$, hence its conjugates $r^{-k}(sr^j)r^k=sr^{j+2k}$, $k\in\Z$, which are pairwise distinct.

\emph{The finite subgroups are $1$ and the groups $\langle t\rangle$ of order $2$, $t$ a reflection.}  A finite subgroup $F$ contains no translation $r^k\ne1$, which has infinite order.  If $F$ contained two distinct reflections $sr^j\ne sr^l$, it would contain their product $sr^j\,sr^l=r^{l-j}\ne1$.  So $F\subseteq\{1,t\}$ for a reflection $t$.

Suppose $C<\infty$.  Let $t$ be a reflection and $I_t=\{i:\phi_i(t)=1\}$.  Then $t\in A_{I_t}$, a normal subgroup (with $A_\varnothing=G$), so $A_{I_t}$ is infinite, and condition~(1), which is necessary by Theorem~\ref{thm:main}(a), gives $\sum_{i\notin I_t}c_i\ge1$.  As $|\phi_i\langle t\rangle|$ is $1$ for $i\in I_t$ and $2$ otherwise,
\[
\frac{|\langle t\rangle|}{\prod_i|\phi_i\langle t\rangle|^{c_i}}=2^{\,1-\sum_{i\notin I_t}c_i}\le1 .
\]
With $F=1$ this gives $\Cfin=1$, and $C=1$ by Theorem~\ref{thm:main}(b).  Hence $C\in\{1,\infty\}$, although $G$ has torsion.
\end{example}

\section{Covolume vectors of lattices and entropy vectors of groups}\label{sec:lattice}

\subsection{Definitions}
A \emph{Euclidean lattice} is a free abelian group $\Lambda$ of finite rank with a positive definite inner product on $\Lambda\otimes\R$.  For a rational subspace $U\le\Lambda\otimes\Q$ put $L_U=\Lambda\cap U$ and $c(U)=\log\operatorname{covol}(L_U)$ (with $c(0)=0$).  Call $\Lambda$ \emph{of class one} if $\operatorname{covol}(\Lambda)=1$ and $c(U)\ge0$ for all rational $U$.  For $m$ rational subspaces $U_1,\dots,U_m$ of a class-one lattice, put $U_S=\sum_{i\in S}U_i$ and $v(S)=c(U_S)$; let $\mathcal A_m\subset\R^{2^m-1}$ be the set of all such vectors $(v(S))_{\varnothing\ne S\subseteq[m]}$ over all class-one lattices and all $m$-tuples.  
(This is the set of covolume vectors \emph{without scaling}.  By Lemma~\ref{lem:Am} it is closed under orthogonal direct sums; for $m\ge3$ it is not closed under multiplication by positive real numbers, while $\mathcal A_1$ and $\mathcal A_2$ are cones.)

For a finite group $G$ with subgroups $G_1,\dots,G_m$ let $h_G(S)=\log[G:\bigcap_{i\in S}G_i]$; this is the entropy vector of a uniformly random coset and is the Chan--Yeung vector of $(G;G_i)$~\cite[Thm.~3.1]{ChanYeung}.
Indeed, let $g$ be uniform on $G$, put $X_i=gG_i$ and $G_S=\bigcap_{i\in S}G_i$.  The tuple $(X_i)_{i\in S}$ and the coset $gG_S$ determine each other, since $xG_i=yG_i$ for all $i\in S$ if and only if $x^{-1}y\in G_S$, and $gG_S$ is uniform on $G/G_S$; so $H((X_i)_{i\in S})=\log[G:G_S]=h_G(S)$.

\subsection{An angular identity}

For two rational subspaces $U,V$ let $\sin\Theta(U,V)$ be the product of the sines of the principal angles between $U$ and $V$ that are not zero (equivalently, between $U\ominus(U\cap V)$ and $V\ominus(U\cap V)$).
Indeed the cosines of the principal angles are the singular values of $P_V|_U$, where $P_V$ is the orthogonal projection onto $V$.  With $W=U\cap V$, $P_V$ is the identity on $W$ and maps $U\ominus W$ into $V\ominus W$ (for $u\perp W$ and $w\in W$, $\langle P_Vu,w\rangle=\langle u,w\rangle=0$), and it maps no unit vector of $U\ominus W$ to a unit vector, since such a vector would lie in $V$, hence in $W$.  So the angles equal to zero come from $W$, and the others are the principal angles between $U\ominus W$ and $V\ominus W$.

\begin{proposition}\label{prop:angular}
For rational subspaces $U,V$ of a Euclidean lattice,
\[
c(U)+c(V)-c(U+V)-c(U\cap V)=\log[L_{U+V}:L_U+L_V]-\log\sin\Theta(U,V).
\]
\end{proposition}

\begin{proof}
Let $W=U\cap V$; $L_W=L_U\cap L_V$ is saturated in $L_U$ and in $L_V$, so a basis $w$ of $L_W$ extends to bases $(w,u')$ of $L_U$ and $(w,v')$ of $L_V$.  By dimension count $(w,u',v')$ is a basis of $L_U+L_V$.  Let $\pi$ be orthogonal projection onto $W^\perp$ and write $|\cdot|$ for the volume of a wedge.  Then $|w\wedge u'\wedge v'|=|w|\,|\pi u'\wedge\pi v'|$, $|w\wedge u'|=|w||\pi u'|$, $|w\wedge v'|=|w||\pi v'|$, and $|\pi u'\wedge\pi v'|=|\pi u'||\pi v'|\sin\Theta(U,V)$, because $\pi U=U\ominus W$ and $\pi V=V\ominus W$ meet in $0$ and have the nonzero principal angles of $U,V$: for orthonormal bases $a$ of $\pi U$ and $b$ of $\pi V$ and $\Omega=(\langle a_k,b_l\rangle)_{k,l}$, the Gram determinant gives $|a\wedge b|^2=\det(I-\Omega^*\Omega)=\prod_k\sin^2\theta_k$, since the eigenvalues of $\Omega^*\Omega$ are the $\cos^2\theta_k$ of the principal angles $\theta_k$ between $\pi U$ and $\pi V$, together with zeros, and passing from $a$ and $b$ to the bases $\pi u'$ and $\pi v'$ multiplies the wedge by $|\pi u'|\,|\pi v'|$.  Hence $\operatorname{covol}(L_U+L_V)\operatorname{covol}(L_W)=\operatorname{covol}(L_U)\operatorname{covol}(L_V)\sin\Theta(U,V)$.  Finally $\operatorname{covol}(L_U+L_V)=[L_{U+V}:L_U+L_V]\operatorname{covol}(L_{U+V})$.  Take logarithms.
\end{proof}

Both terms on the right are $\ge0$, so $c$ is submodular; this is the inequality $H(U+V)H(U\cap V)\le H(U)H(V)$ for heights of subspaces, where $H(U)=e^{c(U)}=\operatorname{covol}(L_U)$ (Schmidt~\cite{Schmidt}, up to a constant; in constant-one form over number fields Struppeck--Vaaler~\cite[Thm.~1]{StruppeckVaaler}).  We do not know a reference that states the identity with its exact defect.

\subsection{Near-independent subspaces}

Let $U_1,\dots,U_m$ be rational subspaces of a lattice $\Lambda$ with $c\ge0$ on all rational subspaces.  Put
\[
p_{ij}=c(U_i)+c(U_j)-c(U_i+U_j)\ (\ge0),\quad P=\sum_{i<j}p_{ij},\quad R=\sum_ic(U_i)-c\Bigl(\sum_iU_i\Bigr),
\]
\[
M=[\Lambda\cap\textstyle\sum_iU_i:\sum_iL_{U_i}].
\]

\begin{theorem}\label{thm:W2F}
If $P\le1/16$ then
\[
0\le R-\log M\le\tfrac83P.
\]
The constants do not depend on the ambient dimension or on $m$.
\end{theorem}

\begin{proof}
Write $A_{ij}=-\log\sin\Theta(U_i,U_j)\ge0$.  Proposition~\ref{prop:angular} and $c(U_i\cap U_j)\ge0$ give
\begin{equation}\label{eq:pair}
c(U_i\cap U_j)+A_{ij}\le p_{ij}.
\end{equation}
Let $P_i,P_{ij}$ be the orthogonal projections onto $U_i$, $U_i\cap U_j$ in the real space.  Write $U_i=W\oplus A$, $U_j=W\oplus B$ with $W=U_i\cap U_j$; then $P_iP_j=P_W+P_AP_B$ and
\begin{equation}\label{eq:HS}
\|P_iP_j-P_{ij}\|_{HS}^2=\operatorname{Tr}(P_AP_B)=\sum_k\cos^2\theta_k\le-\sum_k\log\sin^2\theta_k=2A_{ij},
\end{equation}
using $1-x\le-\log x$.  Let $T\colon\bigoplus_iU_i\to\sum_iU_i$ be the addition map.  The block $(i,j)$ of $T^*T$ is $P_i|_{U_j}$; replace it by $P_{ij}|_{U_j}$ for $i\ne j$ to get $S'$.  By \eqref{eq:HS} and \eqref{eq:pair}, $\|T^*T-S'\|_{HS}^2\le\sum_{i\ne j}2A_{ij}\le4P$.

Let $\mathcal R$ be the span of the pair relations (vectors with $z$ in position $i$ and $-z$ in position $j$, $z\in U_i\cap U_j$).  Then $\mathcal R\subseteq\ker T$.  For $x\perp\mathcal R$ we have $P_{ij}x_i=P_{ij}x_j$, so $\langle P_{ij}x_j,x_i\rangle=\|P_{ij}x_i\|^2\ge0$ and $\langle S'x,x\rangle\ge\|x\|^2$.  Therefore
\begin{equation}\label{eq:frame}
\|Tx\|^2\ge(1-2\sqrt P)\|x\|^2\ge\tfrac12\|x\|^2\qquad(x\perp\mathcal R).
\end{equation}
Hence $\ker T=\mathcal R$, and (applying the argument to any subfamily $S$, whose $P$ is at most $P$) the nonzero spectrum of $TT^*=\sum_{i\in S}P_i$ is $\ge1-2\sqrt P$:
\begin{equation}\label{eq:sumP}
\sum_{i\in S}P_i\ge(1-2\sqrt P)\,P_{\sum_{i\in S}U_i}.
\end{equation}
Since $\ker T=\mathcal R$ over $\R$ and everything is rational, all rational relations among the $U_i$ are generated by the pair relations.

Add the subspaces one at a time: $V_j=\sum_{i<j}U_i$ ($V_1=0$), $\Gamma_j=U_j\cap V_j$.  \emph{Claim 1: $\Gamma_j=\sum_{i<j}(U_j\cap U_i)$.}  If $y=\sum_{i<j}z_i\in U_j$, $z_i\in U_i$, then $(z_1,\dots,z_{j-1},-y)\in\ker T=\mathcal R$ for the first $j$ subspaces, and its $j$th component is a sum of $j$th components of pair relations, which lie in $\sum_{i<j}U_i\cap U_j$.

\emph{Claim 2: $\sum_{i<j}L_{U_j\cap U_i}=L_{\Gamma_j}$.}  Put $W_i=U_j\cap U_i$, $S_k=W_1+\dots+W_k$, $N_k=\sum_{l\le k}L_{W_l}\subseteq L_{S_k}$, $\iota_k=[L_{S_k}:N_k]$.  Then $\iota_1=1$ and
\[
\iota_{k+1}=[L_{S_{k+1}}:L_{S_k}+L_{W_{k+1}}]\cdot[L_{S_k}+L_{W_{k+1}}:N_k+L_{W_{k+1}}]\le[L_{S_{k+1}}:L_{S_k}+L_{W_{k+1}}]\,\iota_k.
\]
By Proposition~\ref{prop:angular} (applied to $S_k,W_{k+1}$) and $c\ge0$ on $S_k\cap W_{k+1}$ and on the angle term, the first factor is at most $\exp(c(S_k)+c(W_{k+1})-c(S_{k+1}))$.  The product telescopes: $\iota_{j-1}\le\exp\bigl(c(W_1)+\sum_{k\ge2}c(W_k)-c(\Gamma_j)\bigr)\le\exp(\sum_{i<j}c(U_j\cap U_i))\le e^P<2$ by \eqref{eq:pair}.  An integer in $[1,2)$ is $1$.  In particular $L_{\Gamma_j}\subseteq\sum_{i<j}L_{U_i}$.

Now put $M_j=[L_{V_j}:\sum_{i<j}L_{U_i}]$ ($M_1=1$) and $\iota'_j=[L_{V_{j+1}}:L_{V_j}+L_{U_j}]$.  Then $M_{j+1}=\iota'_j\cdot[L_{V_j}+L_{U_j}:\sum_{i<j}L_{U_i}+L_{U_j}]$ and the last index equals $M_j$: the natural surjection $L_{V_j}/\sum_{i<j}L_{U_i}\to(L_{V_j}+L_{U_j})/(\sum_{i<j}L_{U_i}+L_{U_j})$ is injective, since an element $s+u$ ($s\in\sum_{i<j}L_{U_i}$, $u\in L_{U_j}$) lying in $V_j$ has $u\in U_j\cap V_j=\Gamma_j$, so $u\in L_{\Gamma_j}\subseteq\sum_{i<j}L_{U_i}$ by Claim 2.  Hence $M=\prod_j\iota'_j$.  Summing Proposition~\ref{prop:angular} for the pairs $(V_j,U_j)$,
\[
R-\log M=\sum_{j=1}^m\bigl[c(\Gamma_j)+A(V_j,U_j)\bigr],\qquad A(V,U)=-\log\sin\Theta(V,U).
\]
Both summands are $\ge0$, proving the lower bound.  For the upper bound, $c(\Gamma_j)\le\sum_{i<j}c(U_j\cap U_i)$ by submodularity and $c\ge0$.  Let $Q_j=P_j-P_{\Gamma_j}$ and $x_j=\operatorname{Tr}(Q_jP_{V_j})$, the sum of the squared cosines of the nonzero principal angles between $V_j$ and $U_j$.  By \eqref{eq:sumP} for $\{i<j\}$, positivity of $Q_j$, $P_{\Gamma_j}\ge P_{ij}$ and \eqref{eq:HS},
\[
x_j\le\frac1{1-2\sqrt P}\sum_{i<j}\operatorname{Tr}(Q_jP_i)\le2\cdot2\sum_{i<j}A_{ij}=4\sum_{i<j}A_{ij}\le4P\le\tfrac14 .
\]
With $\lambda_t=\cos^2\theta_t$ and $\sum\lambda_t=x_j\le\frac14$: $A(V_j,U_j)=-\frac12\sum_t\log(1-\lambda_t)\le\frac{x_j}{2(1-x_j)}\le\frac23x_j\le\frac83\sum_{i<j}A_{ij}$.  Summing and using \eqref{eq:pair},
$R-\log M\le\sum_{i<j}\bigl[c(U_i\cap U_j)+\tfrac83A_{ij}\bigr]\le\tfrac83P$.
\end{proof}

\begin{lemma}\label{lem:Am}
\begin{enumerate}[label=\textup{(\roman*)}]
\item The orthogonal direct sum of two class-one lattices is of class one, and $\mathcal A_m+\mathcal A_m\subseteq\mathcal A_m$.
\item For $m\ge3$, $\mathcal A_m$ is not closed under multiplication by positive real numbers: there is $w\in\mathcal A_m$ with $tw\notin\mathcal A_m$ for all $0<t\le1/(16\log\frac65)$, for instance $t=\frac14$.
\item $\mathcal A_1=[0,\infty)$ and $\mathcal A_2=\{(a,b,c)\in[0,\infty)^3:c\le a+b\}$ \textup{(}coordinates $v(\{1\}),v(\{2\}),v(\{1,2\})$\textup{)}; both are closed under multiplication by positive reals.
\end{enumerate}
Since $\mathcal A_m\subseteq[0,\infty)^{2^m-1}$ contains nonzero vectors, no $\mathcal A_m$ is closed under multiplication by $-1$.
\end{lemma}

\begin{proof}
(i) Let $\Lambda,\Lambda'$ be of class one and $\Lambda\oplus\Lambda'$ their orthogonal sum; its covolume is $1\cdot1=1$.  Let $L$ be a saturated sublattice of $\Lambda\oplus\Lambda'$ and put $K=L\cap\Lambda=L\cap(\Lambda\otimes\R)$.  Then $K=\Lambda\cap U_0$ with $U_0=(L\otimes\Q)\cap(\Lambda\otimes\Q)$, because $L$ is saturated; so $\operatorname{covol}(K)\ge1$ (with $\operatorname{covol}(0)=1$).  Let $\pi$ be the orthogonal projection onto $\Lambda'\otimes\R$.  Then $\pi(L)\le\Lambda'$, and $\pi(L)$ has finite index in the saturated sublattice $\Lambda'\cap(\pi(L)\otimes\Q)$, so $\operatorname{covol}(\pi(L))\ge\operatorname{covol}(\Lambda'\cap(\pi(L)\otimes\Q))\ge1$.  Since $L/K$ is torsion-free, a basis $k_1,\dots,k_a$ of $K$ extends to a basis $k_1,\dots,k_a,l_1,\dots,l_b$ of $L$.  Let $p$ be the orthogonal projection onto the orthogonal complement $E$ of $K\otimes\R$ in $L\otimes\R$.  Then $p(l_1),\dots,p(l_b)$ is a basis of $E$ and of the lattice $p(L)$, and $\operatorname{covol}(L)=\operatorname{covol}(K)\operatorname{covol}(p(L))$.  As $\ker\pi\supseteq\Lambda\otimes\R\supseteq K\otimes\R$, we have $\pi(p(l_j))=\pi(l_j)$, and the $\pi(l_j)$ generate $\pi(L)$ (as $\pi(K)=0$).  Moreover $\ker(\pi|_L)=K$, so $\pi(L)$ has rank $b$ and the $\pi(l_j)$ form a basis of it.  Thus $\pi|_E\colon E\to\pi(L)\otimes\R$ is a linear bijection carrying the basis $p(l_j)$ of $p(L)$ to the basis $\pi(l_j)$ of $\pi(L)$.  Its singular values are at most $\|\pi\|\le1$, so $\operatorname{covol}(\pi(L))=|\det\pi|_E|\operatorname{covol}(p(L))\le\operatorname{covol}(p(L))$.  Hence
\[
\operatorname{covol}(L)=\operatorname{covol}(K)\operatorname{covol}(p(L))\ge\operatorname{covol}(K)\operatorname{covol}(\pi(L))\ge1 .
\]
So $\Lambda\oplus\Lambda'$ is of class one.  Given rational subspaces $U_i$ of $\Lambda$ and $U'_i$ of $\Lambda'$, put $W_i=U_i\oplus U'_i$.  Then $\sum_{i\in S}W_i=U_S\oplus U'_S$ and $(\Lambda\oplus\Lambda')\cap(U_S\oplus U'_S)=L_{U_S}\oplus L'_{U'_S}$, an orthogonal sum, so its covolume is the product.  The vector of $(W_i)$ is therefore the sum of the vectors of $(U_i)$ and $(U'_i)$.

(ii) In the class-one lattice $\Z^3$ (a saturated sublattice has an integral Gram matrix with positive determinant, so covolume at least $1$) take $U_1=\Q e_1$, $U_2=\Q e_2$, $U_3=\Q(1,1,2)$.  The saturated lattices $L_{U_S}$ have the bases $e_1$; $e_2$; $(1,1,2)$; $e_1,e_2$; $e_1,(0,1,2)$; $e_2,(1,0,2)$; and $e_1,e_2,e_3$.  Their Gram determinants are $1,1,6,1,5,5,1$.  So the vector $w=(v(S))_S$ is
\[
v(1)=v(2)=v(12)=v(123)=0,\qquad v(3)=\tfrac12\log6,\qquad v(13)=v(23)=\tfrac12\log5 .
\]
In the notation of Theorem~\ref{thm:W2F}, written as functions of the vector, $P(w)=\sum_{i<j}(w_i+w_j-w_{ij})=0+2\cdot\tfrac12\log\tfrac65=\log\tfrac65$ and $R(w)=\sum_iw_i-w_{123}=\tfrac12\log6$.  (Here $M=|\det(e_1,e_2,(1,1,2))|=2$, and $R(w)-\log M=\frac12\log\frac32$.)  Now let $0<t\le1/(16\log\frac65)$ and suppose $tw\in\mathcal A_3$, realized by rational subspaces of some class-one lattice.  Then $P(tw)=t\log\frac65\le\frac1{16}$, so Theorem~\ref{thm:W2F} gives an integer $M'\ge1$ with $0\le R(tw)-\log M'\le\frac83P(tw)$.  Since $\log\frac65\ge\frac15-\frac1{50}>\frac18$, we have $t<\frac12$, and $\frac12<\frac{\log4}{\log6}$ (as $6<16$); so $R(tw)=\frac t2\log6<\log2$, and therefore $M'=1$.  Hence $\frac t2\log6\le\frac{8t}3\log\frac65$, i.e.\ $6^3\le(6/5)^{16}$, which is false ($6^3\cdot5^{16}>6^{16}$).  So $tw\notin\mathcal A_3$.  For $t=\frac14$: $\frac14\log\frac65\le\frac1{16}$ because $\frac65<\frac54\le e^{1/4}$.  For $m>3$ use $w_m$, the vector of $(U_1,U_2,U_3,0,\dots,0)$.  If $tw_m\in\mathcal A_m$ were realized by $(U'_1,\dots,U'_m)$, then $(U'_1,U'_2,U'_3)$ would realize $tw$, whose coordinates are those of $tw_m$ on the nonempty $S\subseteq[3]$, in $\mathcal A_3$.

(iii) Every coordinate of a vector in $\mathcal A_m$ is $\ge0$ by the class-one condition.  For $m=2$, Proposition~\ref{prop:angular} and $c(U_1\cap U_2)\ge0$ give $c(U_1+U_2)\le c(U_1)+c(U_2)$, so $\mathcal A_2$ lies in the cone stated.  Conversely, for $x\ge0$ the lattice $\Lambda_x=\Z(1,0)+\Z(x,1)\subset\R^2$ has covolume $1$.  A vector $(a+bx,b)$ with $b\ne0$ has length at least $|b|\ge1$, and a primitive vector with $b=0$ is $\pm(1,0)$, so $\Lambda_x$ is of class one.  Its primitive vector $(x,1)$ has $c=\frac12\log(1+x^2)$, which takes every value $s\ge0$; this gives $\mathcal A_1=[0,\infty)$.  In $\Lambda_x$ with $\frac12\log(1+x^2)=s$ the pairs $(U_1,U_2)=(\Q(x,1),\Q(1,0))$ and $(\Q(x,1),0)$ have the vectors $(s,0,0)$ and $(s,0,s)$; exchanging the labels gives $(0,s,0)$ and $(0,s,s)$.  Every point of the cone $\{a,b,c\ge0,\ c\le a+b\}$ is a nonnegative combination of these four rays, which are its extreme rays: $(1,0,0),(0,1,0),(1,0,1),(0,1,1)$.  So by (i) every point of the cone lies in $\mathcal A_2$.
\end{proof}

\subsection{A group vector far from covolume vectors}

Let $G=S_3\times S_3\times S_{65}^3$, where the three factors $S_{65}$ are indexed by the pairs $\{1,2\},\{1,3\},\{2,3\}$.  Let $P_0=\langle(12)\rangle$, $Q_0=\langle(23)\rangle\le S_3$.  Define subgroups $G_1,G_2,G_3\le G$: on the first factor $S_3\times S_3$ take $P_0\times S_3$, $S_3\times Q_0$ and the diagonal; on the $S_{65}$-factor indexed by $\{i,j\}$ take for the labels $i$ and $j$ the stabilizers of two distinct points, and for the third label the whole factor.

\begin{theorem}\label{thm:strict}
Let $v=h_G$ be the vector of $(G;G_1,G_2,G_3)$.  Then all nine elemental inequalities of the three-variable polymatroid are strict for $v$ (the smallest slack is $\epsilon=\log(65/64)$), and no vector of $\mathcal A_3$ is within sup-distance $0.00177$ of $v$.  In particular $v$ is not in the closure of $\mathcal A_3$.
\end{theorem}

\begin{proof}
On $S_3\times S_3$ the indices are $[G:G_1]=3$, $[G:G_2]=3$, $[G:G_3]=6$, $[G:G_1\cap G_2]=9$ ($|P_0\times Q_0|=4$), $[G:G_1\cap G_3]=[G:G_2\cap G_3]=18$ (the intersections are $\{(x,x)\}$ with $x$ in $P_0$ resp.\ $Q_0$), and $[G:G_1\cap G_2\cap G_3]=36$.  So for this factor $p_{ij}=0$ and $R=\log3+\log3+\log6-\log36=\log(3/2)$.  For an $S_{65}$ factor on $\{i,j\}$ the vector is $\log65$ at $i,j$, $0$ at the third label, $\log(65\cdot64)$ on $\{i,j\}$ and on every set containing both, and $\log65$ on pairs containing exactly one of $i,j$ with the third label.  It contributes $p_{ij}=\log(65/64)=\epsilon$ and $0$ to the other pairs, and $\epsilon$ to $R$.  Vectors of direct factors add, so $P=3\epsilon$ and $R=\log\frac32+3\epsilon$.  For the nine elemental inequalities: the monotonicity slacks $h(123)-h(jk)$ are at least $\log2$ (on $S_3\times S_3$ they are $\log2,\log2,\log4$, and the $S_{65}$ factors contribute nonnegative amounts); $I(i;j)=h(i)+h(j)-h(ij)=\epsilon$ for each of the three pairs (zero on $S_3\times S_3$, and $\epsilon$ from the one $S_{65}$ factor on $\{i,j\}$); and $I(i;j\mid k)=h(ik)+h(jk)-h(k)-h(ijk)=\log\frac32+\epsilon$ for each choice of $k$.  All nine are therefore at least $\epsilon$.

Numerically $\epsilon=0.015504\ldots$, $P=0.046513\ldots<\frac1{16}$, $\frac83P=8\epsilon=0.124033\ldots$, $R=0.451978\ldots$.  Exactly: $\frac32>(65/64)^5$ ($R>8\epsilon$), $\frac32(65/64)^3<2$ ($R<\log 2$), $(65/64)^3<e^{1/16}$ ($P<\frac1{16}$).

Let $w\in\mathcal A_3$ with $\|w-v\|_\infty\le r=0.00177$.  $P(w)=\sum_{i<j}(w_i+w_j-w_{ij})$ has coefficient $\ell^1$-norm $9$, $R(w)=\sum w_i-w_{123}$ has $4$, and $R-\frac83P$ has $22$.  So $P(w)\le P+9r<\frac1{16}$, $R(w)\le R+4r<\log2$ and $R(w)-\frac83P(w)\ge R-\frac83P-22r>0$.  By Theorem~\ref{thm:W2F} there is an integer $M\ge1$ with $0\le R(w)-\log M\le\frac83P(w)$.  From $R(w)<\log2$ we get $M=1$, then $R(w)\le\frac83P(w)$, a contradiction.
\end{proof}

\begin{remark}
Theorem~\ref{thm:W2F} has no analogue for groups: for $S_3\times S_3$ alone the redundancy is $\log(3/2)$ and no integer $M$ fits.  The obstruction for lattices is the integrality of the saturation index $M$, an abelian invariant; the group $S_3\times S_3$ escapes it.  Here $\mathcal A_m$ is the set of unscaled covolume vectors; the statement concerns this set only, and says nothing about its closed conic hull.
\end{remark}

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, manuscript
organization, citation checking and language editing.  The author reviewed and
approved the final manuscript and accepts full responsibility for its
contents.

\end{document}